\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}

\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\len}{\operatorname{length}}
\title{Exponential tails for class-group elementary divisors\\ in multivariable Iwasawa towers}
\author{RequireBuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For the usual $p$-class groups of the standard layers in a finitely ramified number-field $\Zp^d$-extension, $d\ge2$, we sharpen the threshold estimate for elementary divisors outside the centered window to exponential decay. We deduce a weighted $\ell^1$ limit for the whole elementary-divisor profile, or equivalently an exponential-weight estimate implying uniform generating-function convergence on a disk of radius greater than one. The centered profile and the fixed-truncation expansion are inputs from the companion paper; no function-field class-number result is used.
\end{abstract}

\section{Notation and statements}
Let $\Gamma\simeq\Zp^d$, $\Lambda=\Zp[[\Gamma]]$, and put $q=p^n$, $Q=q^{d-1}$ and $R_n=\Zp[\Gamma/p^n\Gamma]$. We work with the ordinary $p$-class group $C_n$ of the standard layer (real places split in the Hilbert class field) and the ordinary unramified Iwasawa module $X$. For a finite $\Zp$-module $A$ let $N_j(A)=\dim_{\Fp}(p^{j-1}A/p^j A)$ and let $m_{n,j}=N_j(C_n)-N_{j+1}(C_n)$. Write $\mathcal B$ for the companion's finite multiset of centered shifts, with multiplicities $b_z$, and $u_j$ for the multiplicity of elementary exponent $j$ in $X_{(p)}$. Both have finite support. Let $\alpha_j$ be the second coefficient in the companion's fixed-truncation formula
\[
 \len(C_n/p^j C_n)=q^d\sum_i\min(i,j)u_i+Q\alpha_j+o(Q),
 \qquad \alpha_0=0,
\]
and put $v_j=2\alpha_j-\alpha_{j-1}-\alpha_{j+1}$.

\begin{theorem}[Exponential threshold bound]
For a fixed $b$ as in the companion and some $\varepsilon>0$ (one may take $1/(8d)$), uniformly over all $j>b$ as $n\to\infty$,
\[
 \left|Q^{-1}N_j(C_n)-\#\{\beta\in\mathcal B:n+\beta\ge j\}\right|
       \ll p^{-\varepsilon\min(j,n)}.
\]
In particular, at exponents at least $\delta n$, for any fixed $0<\delta<1$, the number of factors outside the centered positions is $O(Qp^{-\varepsilon\delta n})$.
\end{theorem}

\begin{theorem}[Weighted profile]
For some $R>1$,
\[
 \lim_{n\to\infty}\sum_{j\ge1} R^j
       \left|\frac{m_{n,j}-q^du_j}{Q}-v_j-b_{j-n}\right|=0.
\]
For $j>b$, the numbers $v_j$ are nonnegative and decrease exponentially in the sense $v_j=O(p^{-cj})$ for some $c>0$. If $U,V,P_n$ are the generating functions of $u,v,m_n$ and $B(Z)=\sum_z b_z Z^z$, then
\[
 P_n(Z)=q^dU(Z)+Q\{V(Z)+Z^nB(Z)\}+o(Q)
\]
uniformly on $|Z|\le R$. The Laurent polynomial $B$ causes no pole in $Z^nB$ for all large $n$.
\end{theorem}

\section{Torsion-character estimates and an integral inverse}
We use two purely algebraic consequences of \cite[pp.~1--2 and pp.~5--6, proof of Theorem~4]{fluct}. First, for any fixed series over $\Zp$, the finite $p$-adic valuations at torsion characters are bounded. Indeed Lemma~1 gives finitely many formulas with bounded terms $p^{-k_v}$. Second, if a nonzero $\overline G\in\Fp[[\Gamma]]$ has no factor $[v]-1$ with $v$ primitive, then
\[
 h(\alpha)=\ord_T\overline G((1+T)^\alpha-1),\qquad
 \Pr(h\ge p^a)\ll p^{-2a}
\]
for Haar-random primitive linear forms $\alpha$. For clarity, the proof on pp.~5--6 first bounds $h$ by a constant times the maximum of $p^{v_p(\alpha(v))}$ over a finite list of primitive vectors. A large order forces one large divisibility on that list. In a splitting $\Gamma=\Zp v\oplus W$, replace $\alpha(v)$ by zero. The resulting specialization agrees to the required power of $T$ after a bounded change to the threshold. The restricted series on $W$ is nonzero by the no-binomial assumption, and the restriction of the linear form is primitive once $\alpha(v)$ is divisible by $p$. Its finite list forces a second large divisibility, in $W$. The two linear conditions give the square of the single-divisibility probability. These results apply to the group ring itself and do not assume that the series is an arithmetic characteristic element.

\begin{lemma}[Integral inversion on good characters]
Choose a lift $G$ of such an $\overline G$ having no torsion-character zeros. For any fixed $C_0$ and $1\le j\le n+C_0$,
\[
 N_j(R_n/G^jR_n)\ll Qp^{-j/(8d)}.
\]
\end{lemma}

\begin{proof}
Such a lift is obtained by adding a constant in $p\Zp$ outside a countable set. Put $r=\lfloor j/(8d)\rfloor$, and first take $r\ge1$. For exact conductor $p^t$, write $e_t=(p-1)p^{t-1}$. Call a character good if $t\ge n-r$ and $h(\alpha)<e_r$. This criterion is determined by the direction modulo $p^r$ and is invariant under unit scaling. A character with $h<e_t$ has $v_p(G(\chi))=h/e_t$, by the unique lowest valuation in the one-variable substitution. The remaining ones have uniformly bounded valuation and their proportion is $O(p^{-2t})$. In particular the mean valuation is $O(p^{-t})$. For the upper conductor range, $\mathbb E[h\,1_{h\ge e_r}]\ll p^{-r}$, by summing the direction tail. The truncated order comparisons depend only on the residue direction modulo $p^t$, so the bounds apply also to this finite sampling. Summing the upper exceptional range and the full lower range (including the trivial character) gives
\[
    \sum_{\chi\ \mathrm{bad}}v_p(G(\chi))\ll Qp^{-r}.
\]
Here the two upper-range error terms are bounded using
\[\sum_{t\le n}p^{(d-1)t}p^{-r}\ll Qp^{-r},\qquad \sum_{n-r\le t\le n}p^{(d-2)t}\ll Qp^{-r},\]
respectively; the latter inequality also holds for $d=2$ since $r\le(n+C_0)/(8d)$.

Group the good characters by $t$ and the unit orbit of the direction modulo $p^r$. The rational projector $e$ onto a group is the projector for the corresponding orbit of characters of $p^{t-r}\Gamma/p^n\Gamma$, so $p^{d(n-t+r)}e\in R_n$. This follows by Fourier inversion on just that subgroup: the numerators are Galois-invariant sums of algebraic integers. Normalize the first direction coordinate to $1$, and represent the others by $a_i$ modulo $p^r$. The projection image of the integral group ring is
\[
 eR_n\simeq\mathcal O_t[(\Z/p^{t-r}\Z)^{d-1}],
 \quad \gamma_1\longmapsto\zeta_{p^t},
 \quad \gamma_i\longmapsto\zeta_{p^t}^{a_i}\tau_i,\qquad
 \mathcal O_t=\Zp[\zeta_{p^t}].
\]
The map is surjective because the displayed images generate the ring. Its rational support is precisely the extensions of the chosen orbit, so it gives the claimed identification. Put $P=p^{t-r}$ and write $G=G_0+D$ in this ring, with $G_0$ the value at all $\tau_i=1$, and $D$ in their augmentation ideal $J$. We have $v_p(G_0)<1/P$, and
\[
 J^l\subset p^{\max(0,\lfloor l/P\rfloor-(d-2))} eR_n.
\]
Indeed $(\tau_i-1)^P$ is in $p eR_n$, and the sum of the individual floors of $d-1$ exponents divided by $P$ is at least the floor of their sum minus $d-2$. Now
\[
 G^{-j}=\sum_{l\ge0}(-1)^l\binom{j+l-1}{l}D^lG_0^{-j-l}
\]
converges and $p^{d+1}G^{-j}$ is integral in $eR_n$: $j/P\le1$ for all large $n$ uniformly in this range, and $l/P-lv_p(G_0)$ tends to infinity. Applying the projector bounds separately and adding the results gives
\[
 p^A e_{\rm good}G^{-j}\in R_n,\qquad A=2dr+d+1.
\]
The denominators do not multiply when the projectors are summed.

Put $L_{\rm bad}=R_n\cap(1-e_{\rm good})R_n[1/p]$. For $x\in R_n$ the difference between $p^Ax$ and a $G^j$-multiple in $R_n$ lies in $L_{\rm bad}$. Thus $p^A(R_n/G^jR_n)$ is contained in the image of $L_{\rm bad}/G^jL_{\rm bad}$. The length of that finite module is $j\sum_{\rm bad}v_p(G(\chi))$ by the determinant on this stable lattice. Each order at least $p^j$ contributes at least $j-A$ to the length after multiplication by $p^A$. For all sufficiently large $j$, $A\le j/2$. For the remaining fixed range, sum the same conductor mean over all characters to bound the total determinant valuation by $O(Q)$. This proves the lemma.
\end{proof}

\section{Application at a moving truncation}
We specify which companion-paper input is used \cite{companion}. Its integral comparison uses the finite-layer module $D_n$ and an annihilator $F$ of the $p$-torsion-free part, with factorization modulo $p$ into finitely many primitive binomials $t_i$ to fixed powers and the remaining $\overline G$. For a truncation $s=n+C_0$ bigger than all centered exponents after the fixed initial shift $b$, set $Y=p^bD_n/p^s(p^bD_n)$. The comparison of the summands cut out by $t_i^m$, with $m=O(n)$ chosen sufficiently large, gives the centered counts with error $O(n^4q^{d-2})$. The same error controls comparing the diagonal map with the direct sum of the quotients by these powers and by $G^s$. The companion also identifies $N_j(C_n)$ with $N_j(D_n)$ up to $O(1)$.

For a threshold $l=j-b\le s$, use $Y/p^lY$ and keep each $t_i^m$ but replace $G^s$ by $G^l$. The product still annihilates the truncation: it is divisible by $F^l$ modulo $p$, and $p^l$ and $F$ kill to the required power. The same diagonal-map estimate applies (all powers are still $O(n)$). The truncation does not change the threshold $N_l$ of any of the directional pieces. The remaining quotient is generated by a fixed number of elements over $R_n/G^lR_n$, because it is a quotient of the fixed finitely generated module $p^bX$. Its contribution at this threshold is therefore $O(Qp^{-l/(8d)})$ by the lemma. The comparison error $O(n^4 q^{d-2})$ is absorbed in the claimed exponential estimate. Above $s$ in the shifted scale the centered count is zero, so monotonicity at $s$ gives the same estimate. This proves Theorem~1. Subtracting the centered multiplicities from the count at $\lceil\delta n\rceil$, using two adjacent thresholds at every centered position, gives its factor-count corollary.

\section{Linear bound on the largest exponent}
We give the bound needed to change the decay in $\min(j,n)$ into decay in $j$. Keep the notation of the companion's ordinary class-field presentation. The image $B_n$ of $D_n$ in $C_n$ has kernel invariant under $\Gamma$: after $X$ is made central over the level group, conjugation changes each argument of a commutator only by an element of $X$, and all conjugate differences of inertia generators have already been imposed in $D_n$. Hence at each nontrivial finite character $\chi$, rational specialization of $D_n$ vanishes. A fixed presentation of $X$ plus the inertia relations presents the specialization integrally. An inertia column specializes either to zero or to $p^{n-e}$ times a fixed column, since the norm polynomial at an appropriate root of unity has precisely these two alternatives. Some full-size minor is nonzero at each $\chi$; its value is a power of $p$ of exponent $O(n)$ times the value of one of a fixed finite family of series. The finite valuation bound from \cite{fluct} implies that the specialized integral cokernel is killed by $p^{Cn}$, with $C$ uniform in the character.

Extend coefficients to the integers of a field containing all level characters. For any generator, solve the specialized presentation for $p^{Cn}$ times its value at each nontrivial character, setting the relation coefficients to zero at the trivial character. Fourier inversion with denominator $q^d$, followed by faithful flat descent, gives
\[
 p^{Cn}(q^d-N_\Gamma)D_n=0,\qquad N_\Gamma=\sum_{\gamma\in\Gamma/p^n\Gamma}\gamma .
\]
The norm image of $B_n$ is a quotient of $(B_n)_\Gamma$. This finite group is a quotient of the fixed finitely generated $\Zp$-module $X_\Gamma$ by relation columns polynomial in $q$ with fixed $\mathbb Q_p$ coefficients. Here is the presentation argument. In $G/[G,X]$, the group $X_\Gamma$ is central. Choose ordered lifts of a fixed basis of $\Gamma$. Multiplication in these coordinates differs from addition of the central coordinate by a fixed bilinear commutator correction; taking powers introduces the corresponding binomial correction. The formulas extend from integers to $\Zp$ by continuity. Level commutators are $q^2$ times fixed columns. An inertia ray with fixed depth $e$ has generator raised to $q/p^e$; its conjugate differences are $q/p^e$ times fixed columns. The relations among the projected generators are the kernel of a fixed matrix over $\Zp$ after dividing the projected columns by $q$. Choose a basis of that kernel. Lifting its basis words to the central coordinate introduces only the preceding bilinear and binomial terms, each polynomial of degree at most two in $q$. These terms, the conjugate differences and the level commutators generate the central relations. Indeed, after imposing the commutators, the remaining kernel is generated by those basis words. A nonzero full-size minor therefore has valuation $O(n)$ for all large $n$: there are finitely many fixed polynomials, at least one nonzero, and for a nonzero polynomial its least-degree monomial dominates at $q=p^n$ for large $n$. Thus the norm image is killed by $p^{O(n)}$. The quotient $C_n/B_n$ is a fixed-type finite quotient of $p^n\Gamma$ by its inertia lattices. Combining the annihilators yields $\exp(C_n)\le p^{C_*n}$ for some $C_*$.

\section{Convergence and consequences}
For fixed $j$, two consecutive differences of the companion's fixed-truncation expansion give $(m_{n,j}-q^du_j)/Q\to v_j$. For $j>b$ subtract adjacent threshold estimates and use $u_j=0$ and the linear exponent bound just proved. For some $c>0$ we get
\[
 |m_{n,j}/Q-b_{j-n}|\ll p^{-cj}
\]
uniformly in $n,j$: below $C_*n$ the minimum of $n,j$ is at least $j/C_*$ after enlarging $C_*$, and above it both counts vanish. Passing to the fixed-$j$ limits gives the same bound on $v_j$ and shows its nonnegativity there. For any $1<R<p^c$, dominated convergence (including the finitely many $j\le b$) proves Theorem~2.

For every fixed positive integer $a$ one may replace the exponential weight by the moment weight $j^a$. Consequently
\[
 \sum_j j^a m_{n,j}=
 q^d\sum_j j^a u_j+
 Q\left\{\sum_j j^a v_j+\sum_z(n+z)^a b_z\right\}+o(Q).
\]
For $a=1$ the third class-number coefficient is therefore $\sum_j jv_j+\sum_z z b_z$, with the leading coefficients $\mu=\sum_j ju_j$ and $\ell_0=\sum_z b_z$. This identifies the coefficient, not a stronger error term for the known total-length formula. The excess length above a truncation at $p^{n+h}$, divided by $Q$, tends to $\sum_z(z-h)_+b_z$. This follows from the weighted estimate since the corresponding uncentered sums are exponentially small as the threshold tends to infinity. Taking the second difference in $h$ recovers $b_h$. These results concern the ordinary class groups of standard layers in the abelian tower, not arbitrary intermediate fields or noncommutative towers.

\noindent AI tools used: ChatGPT
\end{document}